\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\aT}{\mathfrak a}
\newcommand{\dd}{\mathrm d}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\br}[1]{\langle #1\rangle}

\newcommand{\ii}{\mathrm i}
\title{Density Damping without Free-Streaming Scattering at Critical Expansion\\[3pt]
\large The three-dimensional repulsive Vlasov--Poisson equation}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small teller.lin@outlook.com\\\small ORCID: 0009-0004-1291-515X}
\date{December 27, 2026 (Revision 1, disclosure update)}
\begin{document}
\maketitle
\begin{abstract}
We study the critically expanding, repulsive Newtonian Vlasov--Poisson system on the fixed three-dimensional torus, with scale factor $a(t)=t^{1/2}$ and the Poisson velocity equilibrium of Fajman and Urban. The exact logarithmic transport clock produces a growing interaction coefficient $Q(\tau)=4\pi\sqrt{t_0}\,e^{\tau/2}$. The density Volterra resolvent reduces to an order-zero Bessel equation. We construct arbitrarily small analytic initial perturbations, neutral and compatible with nonnegative total initial density, for which the linear density contrast damps with envelope $e^{-(b+1/8)\tau}$, where $b=\theta_0$ is the equilibrium width in the unit spatial mode. Nevertheless the exact free-streaming profile fails to converge in phase-space $L^2$ for $0<b\le1/8$. A Hilbert-space double integration by parts separates a boundary oscillation of size $e^{(1/8-b)\tau}$ from an exponentially decaying residual: the profile is bounded but non-Cauchy at equality and has unbounded peaks below it. For this family ordinary $L^2$ scattering holds precisely for $b>1/8$, whereas absolute integrability of the profile forcing holds precisely for $b>3/8$. We distinguish physical density, contrast, and two force conventions, and prove exponential divergence of absolute resolvent and echo majorants used in the subcritical strategy. These are linear and proof-method results, not a nonlinear instability, damping, or scattering theorem.
\end{abstract}

\section{Introduction}
The density observable of a collisionless plasma discards much of its phase-space information. In an expanding background even the physical density can decay simply because of dilution. A stronger question is whether the relative density homogenizes while the whole distribution, after removing exact free transport, nevertheless has no limiting profile.

Fajman and Urban \cite{FU} establish nonlinear damping and free-transport scattering in a prescribed expanding repulsive Vlasov--Poisson model under finite polynomial growth of the scale factor in the transformed time. In particular, for $a(t)=t^q$ their theorem covers $0<q<1/2$. Their Example 2.7 already identifies the logarithmic clock at $q=1/2$. We retain their spatial dimension, period, Poisson normalization, repulsive sign and equilibrium family, and change only the scale exponent to its critical value. The scale factor then grows exponentially in the clock, so neither a direct use of their theorem nor a formal extrapolation of its sufficient Gevrey exponents is justified.

Our answer to the question above is affirmative for the linearized system. The density equation alone does not settle it: the profile is forced by the density multiplied by an increasing coefficient, and the growing frequency of plasma oscillations provides only partial cancellation. The main result below quantifies precisely how much cancellation is available for one explicit analytic family. It also gives a method-level obstruction for the nonlinear problem, even if one grants the intended subcritical generator estimates. We do not construct a nonlinear long-time solution.

\section{Model, clock, and Fourier equations}\label{sec:model}
Fix $t_0>0$, $t\ge t_0$, $x\in\T^3=(\R/2\pi\Z)^3$ and physical peculiar velocity $v\in\R^3$. In the normalization of \cite{FU}, let
\begin{equation}\label{eq:mu}
 \mu(w)=\frac{\theta_0}{\pi^2(\theta_0^2+|w|^2)^2},\qquad
 \theta_0>0,\qquad \int_{\R^3}\mu(w)\,\dd w=1,\qquad
 \widehat\mu(\xi)=e^{-\theta_0|\xi|}.
\end{equation}
For $u=|\xi|>0$, radial integration yields
\[
 \widehat\mu(\xi)=\frac{4\theta_0}{\pi u}\int_0^\infty
 \frac{r\sin(ur)}{(\theta_0^2+r^2)^2}\dd r=e^{-\theta_0 u}.
\]
Indeed integrating by parts reduces the integral to
\[
 \frac u2\int_0^\infty\frac{\cos(ur)}{\theta_0^2+r^2}\dd r
 =\frac{\pi u}{4\theta_0}e^{-\theta_0 u},
\]
using the elementary Fourier integral with poles at $\pm\ii\theta_0$.
At $u=0$ the same result follows by continuity and gives unit mass.
The equilibrium is $f_0(t,v)=\mu(a(t)v)$, the total distribution is $f=f_0+g$, and the perturbation density is $r=\int g\,\dd v$. The equilibrium density is $r_0=a^{-3}$.
With the spatial mean of $W$ fixed to zero the equations are
\begin{align}
 \partial_t g+a^{-1}v\cdot\nabla_xg-\frac{\dot a}{a}v\cdot\nabla_vg
 &=a^{-1}\nabla_xW\cdot\nabla_v(\mu(av)+g),\label{eq:physvp}\\
 \Delta_x W&=-4\pi a^2 r.\label{eq:physp}
\end{align}
In particular the perturbation of the proper peculiar acceleration is $-a^{-1}\nabla_xW$. This is a repulsive plasma, not a gravitational Jeans problem.
The expansion is prescribed externally: in the notation of Appendix A of \cite{FU}, the cancelling background coefficient from (A.4), with repulsive sign, is $-a\ddot a+(4\pi/3)a^{-1}=t^{-1}/4+(4\pi/3)t^{-1/2}$ at $a=t^{1/2}$. No self-consistent Friedmann law is imposed.

Initial data are required to satisfy $\int g(t_0,x,v)\,\dd x\dd v=0$ and $\mu(a(t_0)v)+g(t_0,x,v)\ge 0$. Under sufficient integrability, integrating \eqref{eq:physvp} gives conservation of $a^3\int g$: the transport force is a velocity divergence and the redshift contributes $3\dot a/a$ to the integrated left-hand side. Neutrality therefore propagates.

\subsection{The exact critical transport coordinates}
Set
\begin{align}
 w&=a(t)v,&\tau&=\int_{t_0}^t a(s)^{-2}\,\dd s=\log(t/t_0),\\
 T(\tau)&=t_0 e^\tau,&\aT(\tau)&=a(T(\tau))=\sqrt{t_0}e^{\tau/2},&
 Q(\tau)&=4\pi\aT(\tau)=Q_0e^{\tau/2}.
\end{align}
In particular $T'=\aT^2$. Write
\begin{align}
 p(\tau,x,w)&=g(T(\tau),x,w/\aT),\qquad
 h(\tau,y,w)=p(\tau,y+\tau w,w),\\
 D(\tau,x)&=\int p(\tau,x,w)\,\dd w=\aT^3 r(T(\tau),x).
\end{align}
Thus $D=r/r_0$ is the physical density contrast, and $h$ is the exact free-streaming profile, constant in the absence of interaction. Ordinary scattering here means existence of a strong $L^2(\T^3\times\R^3)$ limit of $h(\tau)$ as $\tau\to\infty$.

At fixed $w$ the redshift term cancels; the characteristics have $\dot x=w/a^2$, $\dot w=-\nabla_xW$ in physical time. With $E[D]=-\nabla_x(-\Delta_x)^{-1}D$ on the zero-mean density, Poisson gives $W_k=4\pi D_k/(\aT |k|^2)$ for $k\ne0$. Hence $QE=-\aT^2\nabla_x W$ and
\begin{align}
 p_\tau+w\cdot\nabla_x p+QE[D]\cdot\nabla_w(\mu+p)&=0,\label{eq:p}\\
 h_\tau&=-QE[D](y+\tau w)\cdot
 [\nabla_w\mu+(\nabla_w-\tau\nabla_y)h].\label{eq:h}
\end{align}
The transformed characteristics satisfy $x'=w$, $w'=QE$. This growing interaction must be kept; logarithmic free streaming by itself does not describe the actual plasma.

\subsection{Fourier convention and exact Volterra equation}
Use $u_k(w)=(2\pi)^{-3}\int_{\T^3}u(x,w)e^{-\ii k\cdot x}\dd x$, and $\hat u_k(\xi)=\int_{\R^3}u_k(w)e^{-\ii\xi\cdot w}\dd w$. Spatial products thus give plain discrete convolution. The primary \cite{FU} writes an unnormalized spatial transform; to convert, multiply each coefficient by $(2\pi)^3$ and include $(2\pi)^{-3}$ in a product convolution. There is no change in the linear kernel. In either convention the sign of the exponent is negative in both variables.

Because $p(\tau,x,w)=h(\tau,x-\tau w,w)$,
\begin{equation}
 D_k(\tau)=\widehat h_k(\tau,k\tau),\qquad D_0=0.
\end{equation}
Neutrality does not imply $h_0(\tau,w)=0$.
Equation \eqref{eq:h} yields
\begin{align}
 \partial_\tau\widehat h_k(\tau,\xi)={}&
 -Q\frac{k\cdot(\xi-k\tau)}{|k|^2}D_k\widehat\mu(\xi-k\tau)\nonumber\\
 &-Q\sum_{l\ne0}\frac{l\cdot(\xi-k\tau)}{|l|^2}D_l
 \widehat h_{k-l}(\tau,\xi-l\tau),\label{eq:fourier}
\end{align}
where the first term is omitted at $k=0$. The factors $\ii l$ and $\ii(\xi-l\tau-\tau(k-l))$ explain both minus signs. Integration at fixed output $\xi=k\tau$ gives, with $b=\theta_0|k|$,
\begin{align}
 D_k(\tau)&=S_k(\tau)-\int_0^\tau Q(s)(\tau-s)e^{-b(\tau-s)}D_k(s)\dd s,\label{eq:vol}\\
 S_k(\tau)&=\widehat h_k(0,k\tau)+N_k(\tau),\nonumber\\
 N_k(\tau)&=-\sum_{l\ne0}\frac{l\cdot k}{|l|^2}\int_0^\tau Q(s)(\tau-s) D_l(s)
 \widehat h_{k-l}(s,k\tau-ls)\dd s.\label{eq:echo}
\end{align}
The echo argument is $k\tau-ls$, not $(k-l)s$ in the interior. Linearization is exactly deletion of $N_k$ and of the quadratic term in \eqref{eq:fourier}.

For reference, if $Q$ were frozen, the repulsive dispersion denominator would be $P(\lambda)=1+Q/(\lambda+b)^2$, with inverse poles $-b\pm\ii\sqrt Q$. Its exact frozen margin on $\Re\lambda\ge0$ is
\[
 \inf |P|=\frac{2b}{\sqrt{4b^2+Q}}.
\]
Indeed, writing $u=b+\Re\lambda$ and $z=u^2+(\Im\lambda)^2$ gives $|P|^2=1-2Q/z+Q(4u^2+Q)/z^2$, minimized at $z=4u^2+Q$ and then $u=b$. The repulsive sign is stable for each frozen $Q$, but the margin is not uniform as $Q$ grows.

\section{Exact resolvent and a differentiated-source estimate}
Let $K(\tau,s)=-Q(s)(\tau-s)e^{-b(\tau-s)}$ and $R=K+K*R$, with triangular convolution in the intermediate time, so $D=S+R*S$. For $U=e^{b(\tau-s)}R(\tau,s)$, the resolvent identity becomes
\[
 U(\tau,s)=-Q(s)(\tau-s)-\int_s^\tau Q(v)(\tau-v)U(v,s)\dd v.
\]
By differentiating twice (and conversely integrating twice),
\begin{equation}\label{eq:osc}
 U''+Q U=0,\qquad U(s,s)=0,\quad U_\tau(s,s)=-Q(s).
\end{equation}
ODE uniqueness, or compact-interval Volterra uniqueness, makes the reduction exact. The energy $U^2+U'^2/Q$ has derivative $-Q'U'^2/Q^2\le0$. Thus $|R|\le \sqrt{Q(s)}e^{-b(\tau-s)}$.

\begin{proposition}[Critical resolvent]\label{prop:res}
Set $X(\tau)=4\sqrt{Q(\tau)}=X_0e^{\tau/4}$. Then
\begin{align}
 R_k(\tau,s)={}&-2\pi Q(s)e^{-b(\tau-s)}\nonumber\\
 &\times[J_0(X(s))Y_0(X(\tau))-Y_0(X(s))J_0(X(\tau))],\label{eq:res}\\
 |R_k(\tau,s)|&\le C Q(s)^{3/4}Q(\tau)^{-1/4}e^{-b(\tau-s)}.\label{eq:resbd}
\end{align}
The constant in the last bound depends on $t_0$ and not on the times.
\end{proposition}
\begin{proof}
Because $X'=X/4$ and $Q=X^2/16$, \eqref{eq:osc} becomes $X^2U_{XX}+XU_X+X^2U=0$. The $X$-Wronskian of $J_0,Y_0$ is $2/(\pi X)$, i.e. the time Wronskian is $1/(2\pi)$ \cite[Sec.~10.5]{DLMF}. Formula \eqref{eq:res} has the required diagonal value and derivative. The classical large positive argument bound $|J_0(X)|+|Y_0(X)|\le C X^{-1/2}$ \cite[Sec.~10.17]{DLMF} extends to $X\ge X_0>0$. Substitution proves \eqref{eq:resbd}.
\end{proof}

The Liouville variation underlying the subcritical oscillator argument remains finite: $\aT^{-1/4}(\aT^{-1/4})''=\aT^{-1/2}/64$ integrates to $t_0^{-1/4}/16$. Replacing $\aT$ by $Q$, its tail integral from $s$ is $Q(s)^{-1/2}/16$. For completeness put $U=-Q(s)^{3/4}Q(\tau)^{-1/4}y$, with phase $\zeta=\int_s^\tau\sqrt{Q(v)}\dd v$. Then $y(0)=0$, $y_\zeta(0)=1$ and $y_{\zeta\zeta}+y=-Q^{-3/4}(Q^{-1/4})''y$. Variation of constants with the sine kernel and Gronwall bound $|y|$ by $\exp(Q(s)^{-1/2}/16)$. The obstruction below is not divergent Liouville variation.

\begin{proposition}[Fixed-mode density estimate]\label{prop:differ}
For $S_k\in C^2$, define $\mathcal D_b=\partial_\tau+b$. The Volterra equation is equivalent to
\begin{equation}\label{eq:differ}
 \mathcal D_b^2 D_k+QD_k=\mathcal D_b^2 S_k,\qquad
 D_k(0)=S_k(0),\quad D_k'(0)=S_k'(0).
\end{equation}
In particular,
\begin{align}
 |D_k(\tau)|\le{}& C_k Q(\tau)^{-1/4}e^{-b\tau}(|S_k(0)|+|S_k'(0)|)\nonumber\\
 &+C Q(\tau)^{-1/4}\int_0^\tau Q(s)^{-1/4}e^{-b(\tau-s)}
 |\mathcal D_b^2S_k(s)|\dd s.\label{eq:differbd}
\end{align}
If the differentiated source is bounded, then
\[
 |D_k(\tau)|\le C_k(1+\tau\mathbf1_{b=1/8})e^{-\min(b+1/8,\,1/4)\tau}.
\]
\end{proposition}
\begin{proof}
The lag kernel $u e^{-bu}$ on $u\ge0$ is the causal fundamental solution of $\mathcal D_b^2$. Apply it inversely to \eqref{eq:vol}; no derivative of $Q(s)$ occurs. The initial conditions also imply the converse by integration. Set $Y=e^{b\tau}D_k$. Then $Y''+QY=e^{b\tau}\mathcal D_b^2 S_k$. The Green function from \eqref{eq:res} without $-Q(s)e^{-b(\tau-s)}$ is bounded by $C Q(s)^{-1/4}Q(\tau)^{-1/4}$; the homogeneous coefficients are bounded by the initial values. Duhamel gives \eqref{eq:differbd}. The convolution is now an elementary convolution of exponentials, with a factor $\tau$ at equality of their rates.
\end{proof}
For the linear source $S_k=\widehat h_k(0,k\tau)$, a sufficient hypothesis is $\int(1+|w|^2)|h_k(0,w)|\dd w<\infty$, which justifies differentiating the Fourier integral twice. This is a fixed-mode estimate; it does not provide a uniform nonlinear generator bound.

\section{An admissible analytic family and its exact thresholds}\label{sec:main}
\begin{theorem}[Contrast damping without ordinary scattering]\label{thm:main}
Fix $t_0>0$ and $\theta_0=b>0$ in \eqref{eq:mu}. There is a real analytic neutral family of initial data $g(t_0,x,v)=dH(x,a(t_0)v)$, with arbitrary sufficiently small nonzero real $d$, such that the total initial distribution is nonnegative and all fixed polynomial velocity weights are allowed in a sufficiently small positive analytic radius. The corresponding linearized repulsive solution has only the spatial modes $\pm e_1$. Its contrast decays with sharp oscillatory envelope $|d|e^{-(b+1/8)\tau}$. For this family:
\begin{enumerate}
 \item If $b>1/8$, the exact free-streaming profile has a strong $L^2$ limit.
 \item If $b=1/8$, that profile is bounded in $L^2$ but non-Cauchy.
 \item If $0<b<1/8$, its $L^2$ norm has unbounded peaks.
 \item The time integral of the $L^2$ norm of the profile forcing is finite if and only if $b>3/8$.
\end{enumerate}
Thus the two thresholds are inclusive on the failure side. These statements concern the specified linear family only.
\end{theorem}

\subsection{Preparation and initial admissibility}
Take $k=e_1=(1,0,0)$. Choose a smooth real step $\chi$ equal to zero on $(-\infty,-1]$ and one on $[0,\infty)$, flat at both transition endpoints. For instance, use $\chi(u)=\psi(u+1)/(\psi(u+1)+\psi(-u))$ with $\psi(t)=e^{-1/t}$ for $t>0$ and zero otherwise. Let
\begin{equation}\label{eq:datum}
 \widehat H_k(\xi)=\chi(\xi_1)e^{-b\xi_1}e^{-\xi_2^2-\xi_3^2},
 \qquad H(x,w)=e^{\ii x_1}H_k(w)+e^{-\ii x_1}\overline{H_k(w)},
\end{equation}
with ordinary inverse velocity Fourier transform $(2\pi)^{-3}\int e^{\ii w\cdot\xi}\widehat H_k(\xi)\dd\xi$.
The minus-mode transform is $\overline{\widehat H_k(-\xi)}$. All derivatives of the datum's transform are Schwartz and, multiplied by $e^{c\br{\xi}}$ for $0<c<b$, are in every polynomially weighted $L^2$. Hence $H$ is Schwartz in velocity, analytic there, and a real trigonometric polynomial in space. For any finite $\sigma$ and finite integer moment order, its velocity-weighted analytic norms are finite.

In physical variables the transform of $dH(x,a_0v)$, $a_0=a(t_0)$, has factor $d a_0^{-3}$ and argument $\xi/a_0$. We may choose
\[
 0<\lambda_0<\min(1,\theta_0,b/a_0,b)
\]
with strict margin for both comoving and physical initial analytic norms; all the finite-order norms scale linearly with $|d|$. In particular the analytic local-data weights through degree two and the generator through degree three of \cite{FU} are satisfied even with arbitrarily small prescribed bounds.
Since $\mu\asymp\br{w}^{-4}>0$ and $H$ is Schwartz uniformly in space, $C_H=\sup|H|/\mu<\infty$. Taking $0<|d|<1/(2C_H)$ ensures $\mu+dH\ge\mu/2$. The spatial mean is zero for every $w$, so neutrality holds exactly. This is positivity of the initial total distribution, not a claim for the subsequent signed linear evolution.

\subsection{Density and oscillator phases}
For the linearized equation the only nonzero modes remain $\pm k$. By \eqref{eq:datum} the free source on the ray is exactly $S_k(\tau)=d e^{-b\tau}$, including at zero. Equation \eqref{eq:differ} has vanishing right-hand side:
\begin{equation}\label{eq:V}
 D_k=d e^{-b\tau}V(\tau),\qquad V''+QV=0,\quad V(0)=1,\quad V'(0)=0.
\end{equation}
In particular this solves the undifferentiated Volterra equation as well, by Proposition~\ref{prop:differ}. From the time Wronskian,
\[
 V=A J_0(X)+ B Y_0(X),\qquad
 A=-\frac{\pi X_0}{2}Y_1(X_0),\qquad B=\frac{\pi X_0}{2}J_1(X_0).
\]
Indeed $J_0'=-J_1$, $Y_0'=-Y_1$ in argument, and $A,B$ cannot both be zero. Define $C_*=(2/(\pi X_0))^{1/2}(A^2+B^2)^{1/2}>0$ and $\phi=\pi/4+\operatorname{atan2}(B,A)$. Classical order-zero and order-one asymptotics \cite[Sec.~10.17]{DLMF} give
\begin{align}
 V(\tau)&=C_*e^{-\tau/8}\big[\cos(X-\phi)+O(X^{-1})\big],\label{eq:vasym}\\
 V'(\tau)&=-C_*\sqrt{Q_0}e^{\tau/8}
 \big[\sin(X-\phi)+O(X^{-1})\big].\label{eq:vdasym}
\end{align}
The second formula uses the order-one expansions, not differentiation of an uncontrolled big-$O$. This proves contrast decay with envelope attained along infinitely many phase maxima, not a pointwise lower bound at the oscillatory zeros.

\subsection{The profile: two integrations by parts in a Hilbert space}
By \eqref{eq:h} at the linear level, the mode obeys
\begin{equation}\label{eq:prof}
 h_k'=QD_k M_\tau,\qquad M_\tau(w)=\frac{\ii k\cdot\nabla_w\mu(w)}{|k|^2}e^{\ii\tau k\cdot w}.
\end{equation}
Here $M_0=\ii\partial_{w_1}\mu$. Multiplication by its phase preserves the $L^2_w$ norm. Moreover $M_\tau'=\ii w_1M_\tau$ and $M_\tau''=-w_1^2M_\tau$ are continuous in $L^2_w$ by dominated convergence, since $\nabla\mu=O(\br{w}^{-5})$. For example direct integration gives
\[
 \norm{M_0}_2^2=\frac{1}{8\pi^2 b^5},\qquad
 \norm{M_0'}_2^2=\frac{3}{40\pi^2 b^3}.
\]
Indeed, $|M_0|^2=16b^2w_1^2/[\pi^4(b^2+|w|^2)^6]$, with angular integrals $4\pi/3$ and $4\pi/5$ for $w_1^2$ and $w_1^4$, respectively, and radial beta factors $B(5/2,7/2)=B(7/2,5/2)=3\pi/256$. The additional two powers of velocity for $M_\tau''$ still give integrability in three dimensions.

Put $L(\tau)=e^{-b\tau}M_\tau$. For $j=0,1,2$, $\norm{L^{(j)}(\tau)}_2\le C_b e^{-b\tau}$. Using $QV=-V''$ in \eqref{eq:prof}, integrate twice on a finite time interval as strong Hilbert-space identities:
\begin{align}
 h_k(\tau)={}&h_k(0)-d\int_0^\tau V''(s)L(s)\dd s\nonumber\\
 ={}&h_k(0)+dV'(0)L(0)-dV(0)L'(0)\nonumber\\
 &-dV'(\tau)L(\tau)+dV(\tau)L'(\tau)
 -d\int_0^\tau V(s)L''(s)\dd s.\label{eq:ibp}
\end{align}
Because $|V(s)|\le C e^{-s/8}$, the last integral converges absolutely in $L^2_w$ for every $b>0$. Set
\[
 h_{*,k}=h_k(0)+dV'(0)L(0)-dV(0)L'(0)
 -d\int_0^\infty V(s)L''(s)\dd s .
\]
Then \eqref{eq:ibp} gives the exact boundary decomposition
\begin{align}
 h_k(\tau)&=h_{*,k}-d e^{-b\tau}V'(\tau)M_\tau+\mathcal R_k(\tau),\label{eq:boundary}\\
 \mathcal R_k(\tau)&=dV(\tau)L'(\tau)+d\int_\tau^\infty V(s)L''(s)\dd s,\nonumber\\
 \norm{\mathcal R_k(\tau)}_2&\le C_b|d|e^{-(b+1/8)\tau}.\label{eq:remainder}
\end{align}
Constants can depend on the fixed $t_0,b$. This is the key all-velocity estimate: no velocity cutoff and no expansion in $w_1/X'$ is made. It controls the Bessel remainder even in regimes where integrating its absolute first-order bound would fail.

For $b>1/8$, \eqref{eq:vdasym}--\eqref{eq:remainder} prove strong convergence to $h_{*,k}$ with error $O(|d|e^{-(b-1/8)\tau})$. For $b=1/8$ the profile is bounded. Along the phases $X-\phi=\pi/2+2\pi n$ its distance from $h_{*,k}$ tends to $|d|C_*\sqrt{Q_0}\norm{M_0}_2>0$. Along $X-\phi=2\pi n$ it converges to $h_{*,k}$, since the derivative remainder divided by $X$ has envelope $e^{-(b+1/8)\tau}$. These sequences exist and diverge in time since $X$ is strictly increasing and unbounded. Thus the profile is non-Cauchy at equality. For $0<b<1/8$ the phase-maximal distance diverges like $|d|C_*\sqrt{Q_0}\norm{M_0}_2 e^{(1/8-b)\tau}$, whereas the zero-sine subsequences still converge to $h_{*,k}$. The triangle inequality with the fixed $h_{*,k}$ proves unbounded profile-norm peaks. The conjugate mode obeys the same estimates; Parseval, with factor $(2\pi)^3$ for the unnormalized spatial integral, transfers these conclusions to the full phase-space norm.

\subsection{Direct non-Cauchy witness}
A shorter independent check of the negative scattering statement is useful. Choose intervals $[u_n,v_n]$ where $X-\phi$ runs from $2\pi n-\pi/6$ to $2\pi n+\pi/6$. Their length is $4\log(1+\pi/(3X(u_n)))\asymp e^{-u_n/4}$. On each late interval $QD_k$ has constant sign and $|QD_k|\gtrsim |d|e^{(3/8-b)u_n}$. Also
$\norm{M_s-M_{u_n}}_2\le|s-u_n|\norm{M'_0}_2$, so $\Re\br{M_s,M_{u_n}}_{L^2}\ge\norm{M_0}_2^2/2$ for large $n$. Pairing the integral of \eqref{eq:prof} with $M_{u_n}/\norm{M_0}_2$ gives
\[
 \norm{h_k(v_n)-h_k(u_n)}_2\ge c_b |d|e^{(1/8-b)u_n}.
\]
This quantitative Cauchy obstruction holds even at equality. The stronger decomposition \eqref{eq:boundary} identifies the boundedness behavior at and below that threshold.

\subsection{Absolute forcing versus conditional scattering}
Equation \eqref{eq:prof} gives exactly $\norm{h_k'}_2=|QD_k|\norm{M_0}_2$. Its envelope is $C|d|e^{(3/8-b)\tau}$, proving absolute time integrability if $b>3/8$. Conversely changing variables from $\tau$ to $X$ transforms the absolute tail integral, up to nonzero constants, into
\[
 \int^\infty X^{1/2-4b}|\cos(X-\phi)+O(X^{-1})|\dd X.
\]
On intervals of fixed phase length around the positive cosine maxima the modulus is bounded below for sufficiently large $X$. Their contributions sum to a constant multiple of $\sum_{n\gg1}n^{1/2-4b}$, divergent exactly for $b\le3/8$, including the harmonic series at equality. Parseval again transfers this to the two-mode solution. This completes Theorem~\ref{thm:main}. In particular the interval $1/8<b\le3/8$ has ordinary scattering owing to conditional time cancellation, despite nonintegrable forcing.

\section{Physical observables and their interpretation}
The proper density perturbation, contrast, potential and two force conventions obey the exact mode identities
\begin{align}
 r_k&=t^{-3/2}D_k,& W_k&=4\pi t^{-1/2}D_k/|k|^2,\
 (\nabla_xW)_k&=\ii k W_k,& (F_{\rm phys})_k&=-t^{-1/2}\ii kW_k .
\end{align}
For bounded contrast the physical density, comoving gradient (called relative force in \cite{FU}) and proper perturbation acceleration decay with bounds $t^{-3/2}$, $t^{-1/2}$ and $t^{-1}$, respectively, merely from dilution and redshift. In the prepared family contrast itself decays. Since $e^\tau=t/t_0$, we have the following sharp envelopes (up to fixed factors; the actual observables oscillate and can vanish):
\begin{center}
\begin{tabular}{ll}
\toprule
Observable & Physical-time envelope\\
\midrule
Density contrast $D_k=r_k/r_0$ & $t^{-b-1/8}$\\
Physical perturbation density $r_k$ & $t^{-b-13/8}$\\
Comoving gradient $(\nabla_xW)_k$ & $t^{-b-5/8}$\\
Proper peculiar force $(F_{\rm phys})_k$ & $t^{-b-9/8}$\\
Profile coefficient $QD_k$ (in clock time) & $t^{3/8-b}$\\
\bottomrule
\end{tabular}
\end{center}
The proper force is absolutely integrable in physical time for every $b>0$. The comoving momentum force has coefficient $\nabla W$ in $\dd t$, or $QD_k$ up to a fixed mode factor in $\dd\tau$. Its absolute mode impulse is finite only for $b>3/8$. Thus a finite proper force impulse does not establish ordinary profile scattering.

If the interaction were turned off altogether, the contrast would be $\widehat h_k(0,k\log(t/t_0))$. Suitable pointwise Fourier tails of Sobolev, Gevrey and analytic types give negative powers of $\log t$, $e^{-c(\log t)^\gamma}$ and powers of $t$, respectively. A bare integrated norm without adequate trace regularity need not bound such ray values. The result of Theorem~\ref{thm:main} instead uses the actual repulsive coupling, not dilution or free phase mixing alone.

\section{Absolute-majorant obstruction at the critical clock}\label{sec:major}
We compare precisely with the subcritical proof structure, not with a claimed necessary condition for the nonlinear equation.
For $\br{k,\xi}=(1+|k|^2+|\xi|^2)^{1/2}$ write
\[
 A_z(k,\xi)=e^{z\br{k,\xi}^\gamma}\br{k,\xi}^\sigma,
 \qquad z(\tau)=\lambda_1(1+\br{\tau}^{-\delta}),\quad \delta>0,
\]
with $0<\gamma\le1$, $0<\lambda_1<\lambda_0/4$, $\lambda_0\le1$ and $\lambda_0<\theta_0$ in the analytic case. Here $\br{\tau}=(1+\tau^2)^{1/2}$. The density and phase-space generators of the primary proof have the form
\[
 F_z=\sup_{k\ne0}|k|^{-\alpha}A_z(k,k\tau)|D_k|,\qquad
 G_z=\sum_{k\in\Z^3}\sum_{|I|\le3}\int A_z(k,\xi)^2
 |\partial_\xi^I\widehat h_k(\xi)|^2\dd\xi ,
\]
with $1/3<\alpha\le1$. The zero spatial profile mode is included; the supremum is over moduli. Let tilde denote evaluation at $z(\tau)$.
Theorem 2.8 of \cite{FU} assumes $\aT\lesssim\br{\tau}^\beta$ for finite $\beta>0$, finite Liouville variation, $\beta'=3\beta/2$, $\gamma>1-2/(3+\beta+\beta')$ and $\sigma>\max(4,2+\beta+\beta')$. Its smallness condition uses the weighted Gevrey norm and the local data assumptions, including positivity, neutrality and moment regularity. The exponent restriction cannot be interpreted with an infinite $\beta$ as a theorem at the endpoint.

\begin{proposition}[Absolute resolvent lower bound]\label{prop:absres}
For every fixed $k\ne0$ and all sufficiently large $\tau$,
\[
 \int_{\tau-2}^{\tau-1}|R_k(\tau,s)|\dd s\ge c_k e^{\tau/4}.
\]
The same lower bound up to constants holds after inserting the sliding-weight ratio
\[
 A_{z(\tau)}(k,k\tau)/A_{z(s)}(k,ks)
\]
and any fixed polynomial time-weight ratio. Consequently no finite polynomial loss can bound the associated absolute integral uniformly by the type of estimate in Corollary 3.3 of \cite{FU}.
\end{proposition}
\begin{proof}
On this fixed-lag interval, the two arguments in \eqref{eq:res} are large and comparable. Uniformly there,
\begin{align*}
 R_k(\tau,s)={}&-e^{-b(\tau-s)}Q(s)^{3/4}Q(\tau)^{-1/4}\\
 &\times[\sin(X(\tau)-X(s))+O(e^{-\tau/4})].
\end{align*}
The coefficient follows exactly by multiplying $2\pi Q(s)$ in \eqref{eq:res} by the factor $2/\big(\pi\sqrt{X(s)X(\tau)}\big)$ from the two Bessel prefactors. Its magnitude is comparable to $e^{\tau/4}$. On the interval of length one the phase $X(s)$ spans length comparable to $e^{\tau/4}$ and has derivative comparable to $e^{\tau/4}$. Changing variables and retaining complete absolute-sine periods shows that the integral of the absolute sine in $s$ is bounded below by a positive constant. The integrated error is $O(e^{-\tau/4})$. For the sliding ratio the difference in the powers of the two brackets is $O(1)$, and the radius difference is $O(\tau^{-1-\delta})$ times a bracket power of order $\tau^\gamma$. Polynomial ratios are bounded above and below; the weighted estimate follows.
\end{proof}

\begin{theorem}[Divergent absolute echo majorant]\label{thm:echo}
For fixed finite $\sigma,\eta$, $\delta>0$, and $0<\gamma\le1$ define the nonnegative coefficient
\[
 C_{k,l}(\tau,s)=(\tau-s)(|k|/|l|)^{1-\alpha}
 \frac{A_{z(\tau)}(k,k\tau)}
 {A_{z(s)}(l,ls)A_{z(s)}(k-l,k\tau-ls)},\quad 0\le s\le\tau .
\]
Even without a loss from the density resolvent,
\begin{equation}\label{eq:echoabs}
 \sup_{\tau\ge0,k\ne0}\sum_{l\ne0}\int_0^\tau
 \aT(s)C_{k,l}(\tau,s)\frac{\br{\tau}^{\eta}}{\br{s}^{\eta}}\dd s=\infty .
\end{equation}
In particular the polynomial time-weight absolute source strategy associated with (4.9)--(4.11) of \cite{FU} cannot extend as stated.
\end{theorem}
\begin{proof}
The coefficient is that of the absolute weighted echo estimate from \eqref{eq:echo}, using $|l\cdot k|/|l|^2\le |k|/|l|$ and the density weights. The factor $4\pi$ multiplying $\aT$ is irrelevant.
First choose $k=l=e_1$ and $s\in[\tau-2,\tau-1]$. The lag is at least one and the second profile denominator samples a bounded nonzero velocity argument at the zero spatial mode. The first weight ratio and time ratio are bounded above and below by the fixed-lag estimates just proved. Therefore this one contribution is $\ge c e^{\tau/2}$. Neutrality constrains $\widehat h_0(s,0)$ but not $\widehat h_0(s,k(\tau-s))$. This local estimate would also defeat a time-weight ratio whose logarithmic derivative stays bounded.

Independently, avoid the zero spatial mode entirely: take $k=e_1$, $l=2e_1$, $s\in[\tau/2,\tau/2+1/4]$. Now $k-l=-e_1$, $k\tau-ls$ is bounded and $l\cdot k/|l|^2=1/2\ne0$. The lag is comparable to $\tau$, and $\br{k,k\tau}$ and $\br{l,ls}$ differ by $O(1)$ uniformly there. Their polynomial ratio is bounded below, and the difference of powers of order $\gamma$ is $O(1)$. Since $z(s)-z(\tau)=O(\tau^{-\delta})$, the exponential ratio is at least $c\exp[-C\max(1,\tau^{\gamma-\delta})]$. The remaining profile weight is bounded, and the time-weight ratio stays comparable to one. Finally $\aT(s)\ge c e^{\tau/4}$. On this interval of fixed length the integral is therefore at least
\[
 c\tau\exp[\tau/4-C\max(1,\tau^{\gamma-\delta})]\longrightarrow\infty ,
\]
because $\gamma-\delta<1$. This establishes \eqref{eq:echoabs} even for genuine nonzero-mode echo geometry.
\end{proof}

Both lower bounds concern deterministic positive majorants, not a lower bound on the actual nonlinear echo or density. Oscillator phases and correlations of the actual distribution may cancel terms. The first failed endpoint extension of an estimate is the absolute resolvent polynomial bound, and the echo obstruction remains even with a hypothetical lossless resolvent.

For clarity, even granting the intended generator hierarchy, its sliding-radius absorption requires a bound of the form $\aT\widetilde F\lesssim\sqrt\epsilon\br{\tau}^{-2-\delta}$ to control the positive energy term involving $\aT\br{\tau}\widetilde F\partial_zG$ by $z'\partial_zG$. The exact derivative is $z'=-\lambda_1\delta\tau\br{\tau}^{-2-\delta}$. The target fails on our linear family for $b\le3/8$ even before weighting: at cosine peaks $\aT|D_k|\asymp |d|e^{(3/8-b)\tau}$. At equality it stays away from zero on those peaks. This is not a necessity assertion for a different nonlinear hierarchy.

\section{Differentiating nonlinear sources: scope and trace limitations}
The differentiated-source estimate suggests a cancellation-aware strategy, but its applicability to nonlinear sources requires new controls. For sufficient finite-time regularity allowing differentiation under sums and integrals, set
$P_{kl}(s,\tau)=\widehat h_{k-l}(s,k\tau-ls)$ and $c_{kl}=l\cdot k/|l|^2$.
Then directly from \eqref{eq:echo},
\begin{align}
 \mathcal D_b^2N_k=-\sum_{l\ne0}c_{kl}\bigg[&
 Q(\tau)D_l(\tau)P_{kl}(\tau,\tau)\nonumber\\
 &+\int_0^\tau Q(s)D_l(s)
 \{2\mathcal D_b P_{kl}+(\tau-s)\mathcal D_b^2P_{kl}\}\dd s\bigg].\label{eq:diffN}
\end{align}
Here $\partial_\tau P=k\cdot\nabla_\xi\widehat h_{k-l}$ at the indicated argument, and the second derivative uses the directional Hessian. The first upper-end contribution vanishes due to the lag, the second is the displayed boundary term. The boundary value is the density mode at $k-l$, including zero when $k=l$ by neutrality. In the interior the resonant argument remains $k\tau-ls$. Neither $Q(s)$ nor $D_l(s)$ is differentiated. Formula \eqref{eq:diffN} is not a uniform estimate.

Two issues must be distinguished.
First, the Poisson transform $e^{-\theta_0|\xi|}$ has a cusp at zero. The bare classical derivatives of orders one, two and three away from zero are locally $O(1),O(|\xi|^{-1}),O(|\xi|^{-2})$, respectively; a uniformly bounded exponential pointwise derivative claim such as (4.1) in \cite{FU} is not literally valid for them.
The actual linear factor is $(k\cdot\eta)e^{-\theta_0|\eta|}/|k|^2$ with $\eta=\xi-k\tau$. It is $C^1$ at zero and, after subtracting the linear part, its derivative of order $j\le3$ is locally $O(|k|^{-1}|\eta|^{2-j})$. Differentiating on punctured balls and shrinking the removed sphere shows these are weak derivatives: boundary terms for the successive differentiation vanish, since the derivatives of order at most two stay bounded and the sphere has area $O(\varepsilon^2)$. The worst third derivative is locally in $L^2$ in three dimensions, by $\int_0^1 r^2r^{-2}\dd r<\infty$. At infinity derivatives are exponentially decreasing up to polynomial factors. A translated Gevrey weight costs at most $C A_z(k,k\tau)\br{\eta}^\sigma e^{z\br{\eta}^\gamma}$ for the nonnegative $\sigma$ used in the generator; this is harmless for analytic $z<\theta_0$. This repairs the relevant velocity regularity only, not the full generator inequality. In particular a supremum in $k$ cannot by itself make the squares of $|k|^{\alpha-1}$ summable in 3D. We do not certify a corrected full hierarchy.

Second, $G_z$ controls local $H^3_\xi$ norms, which by Sobolev embedding control values and first derivatives at points in dimension three. It does not control second derivative values uniformly. At a fixed $\xi_*$ take a smooth compactly supported bump $\varphi$ with nonzero directional Hessian at zero, and rescale it to $\varepsilon^{3/2}\varphi((\xi-\xi_*)/\varepsilon)$. Each $L^2$ derivative of order $j\le3$ is $O(\varepsilon^{3-j})$, while the Hessian at $\xi_*$ is of order $\varepsilon^{-1/2}$. Fixed smooth positive weights on this compact set preserve the counterexample. Therefore applying \eqref{eq:differbd} to \eqref{eq:diffN} requires additional regularity, or a weaker trace formulation with new estimates. The explicit initial source in Theorem~\ref{thm:main} is smooth along its ray and the proof of \eqref{eq:boundary} uses actual $L^2_w$ moments, not pointwise derivatives of the bare equilibrium transform.

\section{Comparison and limitations}\label{sec:scope}
The logarithmic clock, the density Volterra structure and the oscillator approach already occur in \cite{FU}. Our endpoint-specific analysis consists of the exact Bessel solution, a prepared positive-compatible analytic datum, the full-profile boundary identity and its two thresholds, and the explicit absolute majorant divergences. The normalization here follows the physical equations (1.2) and the defining clock integral of the primary version, not isolated slips in displayed transformed formulas. In particular $T'=a^2$, both nonlinear and linear signs in \eqref{eq:fourier} are negative, and the echo argument is $k\tau-ls$. The derivative $R_\tau(s,s)=-Q(s)$ excludes a pure quadratic diagonal-lag bound at fixed $s$; for the auxiliary difference $e^{b(\tau-s)}(K-R)$ the forcing in its oscillator equation is $-Q(\tau)Q(s)(\tau-s)$. These checks do not amount to a re-audit of the full subcritical theorem.

The threshold $b=\theta_0=1/8$ uses the fixed period-$2\pi$ unit mode and the physical Poisson equilibrium, whose width can be any strictly positive number. The special value $\theta_0=1$ lies in the absolutely integrable regime for this family. Neither threshold is asserted for arbitrary linear data, for different normalizations, or in a nonlinear setting. Above $1/8$ we prove $L^2$ convergence, not necessarily a limit in every positive Gevrey radius.

There is one conditional implication for a perturbative nonlinear bound: if the nonlinear flow map at equilibrium is differentiable in a compatible norm for each fixed regular time, then a time-uniform estimate of the profile norm proportional to the initial amplitude would imply the corresponding uniform estimate for its linear derivative. For $b<1/8$ this contradicts the unbounded linear peaks. The argument differentiates at each fixed time before taking large linear times and never exchanges limits. We do not prove such differentiability here. This observation does not exclude a weaker nonlinear estimate, for example size $\epsilon$ from data of size $\epsilon^2$, saturation, or modified scattering. At $b=1/8$ there is no linear norm blowup.

The nonlinear endpoint is open in this analysis: no nonlinear failure of damping or scattering and no nonlinear endpoint existence or asymptotic theorem is established. The first missing cancellation estimate is a sufficiently small differentiated source \eqref{eq:diffN}, including its growing boundary coefficient and its resonant interior in a suitable trace-compatible space. The absolute majorants are not a substitute for that estimate. The distinction from subcritical damping in \cite{FU} is a comparison to that specific theorem and proof method, not a claim of exhaustive priority.

\section{Conclusion}
In the actual three-dimensional repulsive linearized plasma at $a(t)=t^{1/2}$, true contrast damping can coexist with failure of ordinary free-streaming scattering. The oscillating profile boundary, rather than density alone, determines the sharp $1/8$ threshold of the constructed family. Absolute forcing integrability has the separate $3/8$ threshold. The exponentially growing coupling defeats the subcritical absolute resolvent and echo strategy even though the Liouville variation stays finite. This separates observable damping from a strong phase-space asymptotic statement without drawing conclusions about nonlinear long-time dynamics.

\paragraph{Reproducibility.}
All statements use explicit analytic identities, real Bessel asymptotics and elementary estimates; no numerical simulation or experiment is used as proof. The accompanying public-source package describes how to check the formulae and rebuild the manuscript.

\section*{AI disclosure}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\enlargethispage{\baselineskip}
{\small
\bibliographystyle{plain}
\bibliography{T190_A_Rev1}}

\begin{thebibliography}{1}

\bibitem{FU}
David Fajman and Liam Urban.
\newblock Landau damping on expanding backgrounds.
\newblock arXiv:2604.14911v1, 2026.
\newblock Version 1, 16 April 2026. \url{https://arxiv.org/html/2604.14911v1}.

\bibitem{DLMF}
{NIST Digital Library of Mathematical Functions}.
\newblock Chapter 10: Bessel functions.
\newblock Sections 10.5, 10.6 and 10.17.
\newblock \url{https://dlmf.nist.gov/10}.

\end{thebibliography}
\end{document}